\documentclass[10pt,twocolumn]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{microtype}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage{graphicx}
\usepackage{amsmath,amsthm,mathtools}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{bm}
\usepackage{booktabs,array,longtable,needspace}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Local Gibbs stationarity: generic rigidity and distributed sampling on finite stars},pdfauthor={Mark Gladden}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\cV}{\mathcal V}\newcommand{\cL}{\mathcal L}
\newcommand{\cD}{\mathcal D}\newcommand{\cN}{\mathcal N}
\newcommand{\id}{\mathrm{id}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\artifact}{\texttt{retained\_input/science/}}
\newcommand{\file}[1]{\nolinkurl{#1}}
\numberwithin{equation}{section}
\title{Local Gibbs stationarity:\\generic rigidity and distributed sampling on finite stars}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{4 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study whether a prescribed Gibbs state can be stationary under a sum of strictly local generators. For every fixed positive inverse temperature, we prove that a generic inhomogeneous nearest-neighbor qubit Hamiltonian has only its Hamiltonian commutator as a stationary Hermiticity-preserving, trace-annihilating local map. This holds for consecutive pairs on open chains of length $N\ge12$ and rings of length $N\ge18$; separate extensions cover consecutive triples and arbitrary-distance pairs for $N\ge72$. Complete positivity and termwise stationarity are not assumed in these obstructions. The proof joins exactly certified finite seeds by weak links: the energy-resolved response has larger Schmidt rank than any allowed local repair. In contrast, explicit three- and four-spin Heisenberg stars have identity-only Gibbs-preserving channels on every proper subsystem, yet admit primitive exact samplers on their original energy edges in certified hot regimes. The three-spin construction is analytic; the connected four-spin construction uses a certified positive baseline and an exact residual correction at $\beta=1/200$, with a Hilbert--Schmidt target neighborhood of radius $10^{-12}$. These examples also exclude nonscalar common linear defect witnesses. The results distinguish distributed stationarity from single-subsystem preservation. They do not give a classification at every fixed support length, an approximate-sampling obstruction, or a scalable preparation algorithm.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}
Does a local energy admit an exact Gibbs sampler with equally small elementary supports? This question is stronger than asking whether a state can be prepared by a circuit of local gates, and weaker than requiring every local generator term to preserve the state separately. If $\delta_A=[(\Phi_A-\Id)\otimes\id_{A^c}](\rho)$ is the defect of a local channel, distributed stationarity requires $\sum_A\delta_A=0$, not $\delta_A=0$ for each $A$. An obstruction confined to one region therefore cannot settle the distributed problem.

This paper gives two answers with deliberately different hypotheses. For generic inhomogeneous chains, the complete signed local stationarity space reduces to the Hamiltonian commutator line, excluding dissipative sampling in the tested support classes. For two small noncommuting Heisenberg stars, every individual proper-region preserver is trivial, but positive channels on the original energy edges have cancelling defects and converge to the exact Gibbs state. The stars are not exceptions to the large-size theorem. They show why its full distributed calculation is necessary. Table~\ref{tab:scope} keeps the quantifiers and supports separate.

The main technical contribution is the construction of complex local-eigenoperator witnesses at unbounded lengths. The linear framework is established: Bairey and collaborators use complete Hamiltonian--Kossakowski stationarity constraints to learn local Lindbladians \citep[Sec.~II and App.~A]{Bairey2020}; Qi and Ranard develop covariance reconstruction and witness-to-genericity arguments \citep[Secs.~2.2--2.3]{QiRanard2019}; and Xie, Xue, and Zhang use complex covariance for non-Hermitian parent operators \citep[Eq.~(8)]{Xie2024}. Here finite exact seeds, a weak-link rank obstruction, and a sparse signed-GKS transfer supply the witness that a dimension count or a real covariance calculation would not establish.

Locality conventions are essential to the comparison. Commuting-system Gibbs samplers already illustrate that an update's conditioning neighborhood can exceed the support of one energy term \citep[Sec.~IV]{Kastoryano2016}. Exact noncommutative samplers use dressed, quasi-local operators \citep{Chen2025,ChenNature2025,Ding2025}; local-circuit constructions control the errors introduced by spatial truncation \citep[Theorems~1--3]{Hahn2026}. Strictly local time-dependent system--ancilla couplings likewise need not produce strictly supported elementary system generators \citep[Secs.~II--III]{HahnDriving2026}. None of these constructions is excluded by an exact rank obstruction at a prescribed elementary support.

The closest stabilization results separate other hypotheses. Boundary-driven obstructions confine dissipation to a proper subsystem \citep[Theorem~1 and App.~A]{Carlen2025}. Frustration-free quasi-local stabilization requires the target to be stationary term by term, and already includes noncommuting Gibbs examples with suitable larger neighborhoods \citep[Theorem~9 and Sec.~5.4.2]{Johnson2016}. Target-first design also permits broader dynamical classes, with explicit local constructions for commuting stabilizer energies \citep[Secs.~3.1--3.2]{Guo2025}. Cancellation itself is elementary and appears explicitly in Ref.~\citep[Example~IV.3]{Liu2026}. The finite examples here instead combine a prescribed noncommuting local energy, its original edges as dissipative supports, rigidity on every proper region, strictly positive local channels, and primitive distributed convergence.

Section~\ref{sec:model} fixes the map spaces and summarizes the results. Section~\ref{sec:generic} proves generic rigidity. Section~\ref{sec:proper} derives the single-region test from no-disturbance structure; Sections~\ref{sec:three} and \ref{sec:four} construct the samplers. Section~\ref{sec:witness} identifies the resulting limitation of common linear witnesses. The appendices contain finite certification details, while Section~\ref{sec:verification} separates analytic, exact-computational, and formal evidence. Figure~\ref{fig:supports} depicts the distinct support geometries.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/support_schematic.pdf}
\caption{Supports in the two parts of the argument. (a) The generic large-chain proof joins certified finite blocks by sufficiently small weak links. (b,c) The finite constructions use precisely the energy edges of the displayed three- and four-spin stars; edge labels give their Heisenberg couplings. In the certified hot regimes, the nonzero individual channel defects cancel in their sum even though every proper subsystem is rigid at the central Hamiltonian. This is a support schematic, not a size-uniform gap or performance comparison.}
\label{fig:supports}
\end{figure*}

\section{Locality, stationarity, and the main conclusions}\label{sec:model}
Consider $N$ qubits with Hilbert space $(\C^2)^{\otimes N}$. We use unnormalized Pauli strings, omit the scalar part of a Hamiltonian, and write
\begin{equation}
 \rho_\beta(H)=\frac{e^{-\beta H}}{\Tr e^{-\beta H}},\qquad 0<\beta<\infty.
\end{equation}
All states in the results are finite-dimensional. A map supported on $A$ means $T_A\otimes\id_{A^c}$, not an operator whose expansion merely contains low-body-order terms. A linear map is \emph{trace-annihilating} when $\Tr T_A(X)=0$ for every $X$; this is the infinitesimal trace-preservation condition.

For a specified family of allowed regions $\mathcal S$, let $\cV_{\mathcal S}$ be the real vector space of sums of supported Hermiticity-preserving, trace-annihilating maps. We call this a \emph{signed map space}: its elements need not generate positive evolution. The physical class contained in it is
\begin{equation}\label{eq:gksl}
 \begin{aligned}
 \cL(X)&=-i[K,X]+\sum_\mu\cD_{L_\mu}(X),\\
 \cD_L(X)&=LXL^\dagger-\tfrac12\{L^\dagger L,X\},
 \end{aligned}
\end{equation}
where each jump is individually supported on an allowed region and $K$ is a sum of allowed-region Hermitian terms. Complete positivity is imposed on physical generators, but not in defining $\cV_{\mathcal S}$.

On a chain, $\cV_r(N)$ permits intervals of at most $r$ consecutive sites. On a ring these are cyclic intervals. Here $r$ is a support length in sites, not a graph-distance radius. The distinct space $\cV_{[2]}(N)$ permits every one- or two-site subset, with no distance restriction. The energy Hamiltonian is nearest-neighbor in each of the generic theorems, even when the allowed generator is larger. Scalar shifts of $K$ are immaterial.

For a fixed target define the evaluation map
\begin{equation}\label{eq:evaluation}
 E_\rho:\cV_{\mathcal S}\longrightarrow\operatorname{Herm}_0(2^N),
 \qquad E_\rho(T)=T(\rho).
\end{equation}
Here $\operatorname{Herm}_0$ denotes traceless Hermitian matrices. We distinguish three demands: $E_\rho(T)=0$ for a sum of local maps; $(\Phi_A\otimes\id)(\rho)=\rho$ for one local channel; and convergence of a physical semigroup from every initial state to $\rho$. Only the last is called a \emph{primitive sampler} here, with a faithful target.

\begin{table*}[t]
\centering\small
\begin{tabular}{p{.22\textwidth}p{.31\textwidth}p{.38\textwidth}}
\toprule
Setting & Quantifiers and allowed supports & Conclusion \\
\midrule
Generic chains/rings & Fixed $\beta>0$; consecutive pairs; open chains $N\ge12$, rings $N\ge18$ & Signed stationary space is $\R\{-i[H,\cdot]\}$ \\[3pt]
Generic chains/rings & Fixed $N\ge72$, fixed $\beta>0$; consecutive triples & Same conclusion in $\cV_3$, separately \\[3pt]
Graphs with a spanning path & Fixed $N\ge72$, fixed $\beta>0$; arbitrary pairs & Same conclusion in $\cV_{[2]}$, separately \\[3pt]
Three-spin unequal star & All proper regions at all $\beta>0$; original edges for $0<\beta\le\tfrac12\log(101/100)$ & Individual preservation is trivial; two-edge primitive sampling nevertheless exists \\[3pt]
Four-spin unequal star & All proper regions at all $\beta>0$; original edges at $\beta=1/200$ & Individual preservation is trivial; three-edge primitive sampling nevertheless exists \\[3pt]
Four-spin target neighborhood & Hilbert--Schmidt radius $10^{-12}$ about the displayed Gibbs state & Sampling and one-/two-site rigidity persist; the all-proper-region rigidity radius is not specified \\
\bottomrule
\end{tabular}
\caption{Distinct stationarity statements. The first three rows hold on open dense, full-measure subsets of the full inhomogeneous energy families on the stated graphs, separately at each fixed size and inverse temperature. The consecutive-triple and arbitrary-pair map spaces are not united in any asserted theorem. The size bounds are sufficient certificate thresholds, not identified transitions.}
\label{tab:scope}
\end{table*}

For channels we use the unnormalized input-first Choi matrix
\begin{equation}\label{eq:choi}
 J(\Phi)=\sum_{i,j}|i\rangle\langle j|\otimes\Phi(|i\rangle\langle j|).
\end{equation}
On a two-qubit region the maximally mixed replacement channel has $J=I_{16}/4$. All trace-norm bounds below use $\norm{X}_1$, not half of that quantity. Hilbert--Schmidt norm is $\norm{X}_{\HS}=(\Tr X^\dagger X)^{1/2}$, and an unadorned operator norm is the spectral norm.

\Needspace{17\baselineskip}
\section{Generic signed stationarity rigidity}\label{sec:generic}
\begin{theorem}[Generic large-chain rigidity]\label{thm:generic}
For every fixed $\beta>0$, the following statements hold on an open dense, full-measure set of nearest-neighbor Hermitian Hamiltonians in the full inhomogeneous coefficient family:
\begin{align}
 \ker E_{\rho_\beta}\big|_{\cV_2(N)}
   &=\R\{-i[H,\cdot]\}, &&N\ge12,\label{eq:r2}\\
 \ker E_{\rho_\beta}\big|_{\cV_3(N)}
   &=\R\{-i[H,\cdot]\}, &&N\ge72,\label{eq:r3}\\
 \ker E_{\rho_\beta}\big|_{\cV_{[2]}(N)}
   &=\R\{-i[H,\cdot]\}, &&N\ge72.\label{eq:allpairs}
\end{align}
Equation~\eqref{eq:r2} holds on open chains for $N\ge12$ and on rings for $N\ge18$. Equation~\eqref{eq:r3} holds on open chains and rings; \eqref{eq:allpairs} uses open-chain energies. The generic set may depend on $N$, $\beta$, and the tested map space. Genericity is not asserted within translation-invariant, rotation-invariant, or other lower-dimensional coefficient families. In \eqref{eq:allpairs}, the energy family may be enlarged to any graph containing a spanning path, while the generator still permits every pair. Each conclusion excludes nonzero dissipation and primitive sampling in its stated physical subclass, with arbitrary coherent corrections in the same support class.
\end{theorem}
The proof is computer-assisted in its finite inputs and analytic in its unbounded-length step. Pair-support witnesses use blocks of lengths $6,7,9,10$; the last two are obtained by restricting the certified triple-operator domain. Triple and arbitrary-pair witnesses use lengths $9,10$. Periodic gluing requires at least three blocks. These sufficient thresholds are not claimed to be optimal.

\paragraph{Proof route.}
The finite certificates give a one-dimensional \emph{complex} local-eigenoperator kernel on each block. Two-block excitation sectors identify the product kernel and eliminate all crossing operators. An energy-denominator response then locks the block coefficients together, because its Schmidt rank exceeds the local repair budget. An analytic rank-lifting lemma turns this first-order obstruction into an actual coupled ground-state witness. Sparse GKS locality transfers the result to signed maps, and a low-temperature limit followed by analytic genericity reaches each fixed $\beta>0$.

\subsection{Canonical coordinates and the complex kernel}
Let $P_1,\ldots,P_M$ be the distinct nonidentity Pauli strings in the allowed local-operator span. Every map in the signed space has a canonical representation
\begin{equation}\label{eq:signedgks}
 \begin{aligned}
 T(X)={}&-i[K,X]\\
 &+\sum_{a,b}C_{ab}\left(P_aXP_b-\tfrac12\{P_bP_a,X\}\right),\\
 & C=C^\dagger,
 \end{aligned}
\end{equation}
where $C_{ab}=0$ whenever $\supp P_a\cup\supp P_b$ is not contained in an allowed region. There is no requirement that $C\succeq0$. These are the complete Hamiltonian--Kossakowski coordinates, not a diagonal-rate or selected-jump ansatz; overlapping one-site coordinates are counted only once. This is the stationarity parametrization underlying the learning approach of Ref.~\citep{Bairey2020}.

Suppose $H=\sum_a h_aP_a$ has normalized nondegenerate ground vector $g$, and put
\begin{equation}\label{eq:S}
 Q_g=I-|g\rangle\langle g|,\qquad S_gz=Q_g\sum_a z_aP_ag.
\end{equation}
The relevant hypothesis is
\begin{equation}\label{eq:complexkernel}
 \ker_{\C}S_g=\C h.
\end{equation}
It concerns all complex local eigenoperators. Real covariance uniqueness would be insufficient: $X|0\rangle$ and $Y|0\rangle$ are independent over $\R$, but $(X+iY)|0\rangle=0$. Complex covariance is an established object \citep{Xie2024}; our use of \eqref{eq:complexkernel} must retain that stronger domain.

\begin{lemma}[Sparse signed-GKS transfer]\label{lem:transfer}
Assume \eqref{eq:complexkernel}. Form the forbidden graph on active indices $a$ with $h_a\ne0$, placing an edge whenever the corresponding $C_{ab}$ is required to vanish by locality. Suppose this graph is connected and has an odd cycle, and every inactive index has a forbidden edge to some active index. Then
\[
 T(|g\rangle\langle g|)=0\quad\Longrightarrow\quad
 C=0,\qquad K\in\R H
\]
for every $T$ of the form \eqref{eq:signedgks}.
\end{lemma}
\begin{proof}
Compress stationarity on both sides by $Q_g$. The Hamiltonian and anticommutator parts disappear, leaving $S_gCS_g^\dagger=0$. Since $S_g$ is injective on $h^\perp$, this is equivalent to vanishing of the compression of $C$ to $h^\perp$. Hermiticity then gives
\begin{equation}\label{eq:ranktwo}
 C=hv^\dagger+vh^\dagger
\end{equation}
for some complex $v$. On active coordinates set $z_a=v_a/h_a$, using the real coefficients of Hermitian $H$. A forbidden entry imposes $z_a+\overline{z_b}=0$: imaginary parts agree across an edge, while real parts change sign. Connectivity and an odd cycle force all real parts to vanish and all imaginary parts to agree. This contribution to \eqref{eq:ranktwo} is zero. A forbidden active--inactive entry forces the inactive component of $v$ to vanish as well. Thus $C=0$. Finally, $[K,|g\rangle\langle g|]=0$ and \eqref{eq:complexkernel} give $K\in\C H$; Hermiticity makes the coefficient real.
\end{proof}

For support length $r$, nonzero on-site fields suffice to connect the forbidden pattern once the chain is long enough; sites $1,r+1,2r+1$ supply an odd cycle on an open chain. For arbitrary pairs, two on-site labels are never a forbidden pair. One must instead use distinct active energy-bond supports, whose unions have at least three sites. Three such supports provide the odd cycle; every on-site label connects to a nonincident active bond, and each inactive two-site label connects to a different active bond. Appendix~\ref{app:coordinates} supplies the support details. The actual glued Hamiltonians satisfy these conditions. Positivity has not entered the transfer.

\subsection{Finite inputs}
The finite seed requirements are a unique ground state, \eqref{eq:complexkernel} in the \emph{complete tested operator domain}, nonzero on-site fields, and enough distinct excited energies with nonzero transition amplitude under each end-site $X$. The retained exact certificates discharge these requirements as follows.
\begin{table*}[t]
\centering\small
\begin{tabular}{lrrrr}
\toprule
Tested operator domain & Seed size & $M$ & Centered rank & End transitions \\
\midrule
Consecutive pairs &6&63&62&63\\
Consecutive pairs &7&75&74&127\\
Consecutive triples &9&351&350&16\\
Consecutive triples &10&399&398&16\\
Arbitrary pairs &9&351&350&32\\
Arbitrary pairs &10&435&434&32\\
\bottomrule
\end{tabular}
\caption{Certified finite inputs. The augmented orbit $[g,P_1g,\ldots,P_Mg]$ has rank $M$; centering removes the identity direction and gives rank $M-1$. Equal dimensions in two rows do not mean the domains or certificates are interchangeable. Transition counts are available at each end separately.}
\label{tab:seeds}
\end{table*}

The six- and seven-site checks use exact integer Hamiltonians, irreducible characteristic polynomials, modular orbit minors, and boundary Krylov ranks. The nine- and ten-site checks use dyadic eigenvector and inverse proposals together with exact rational spectral and residual enclosures. In the triple domain, the certified inverse-error bounds are below $3.313\times10^{-5}$ and $1.398\times10^{-5}$; in the all-pairs domain they are below $1.046\times10^{-5}$ and $1.455\times10^{-5}$. Each is strictly less than one by rational comparison, not by a numerical rank tolerance. Appendix~\ref{app:seeds} describes the certification logic and identifies the machine-readable inputs. The two larger support classes require different orbit certificates even though they use the same underlying nine-/ten-spin energy Hamiltonians.

\subsection{Product kernels include all crossing operators}
Tile an open chain by seed blocks of lengths $b_j\ge r$, and write $H_0=\sum_jH_j$, $G=\bigotimes_jg_j$. For each chosen end $\eta\in\{\mathrm L,\mathrm R\}$, let $B_{j,\eta}^a$ be the span of centered actions on $g_j$ of traceless operators on the $a$ sites at that end. The two ends define separate spaces, not their union. For $0\le a\le r-1$,
\begin{equation}\label{eq:boundarydim}
 B_{j,\eta}^a\subseteq B_{j,\eta}^{a+1},\qquad \dim B_{j,\eta}^a=4^a-1.
\end{equation}
Indeed, a dependence would be a local eigenoperator supported on those boundary sites. The seed kernel would make it proportional to $H_j$, impossible because $H_j$ has a nonzero field outside that region.

Any allowed geometric Pauli string is internal to one block or crosses one boundary. Projecting the centered action of a crossing string onto the sector where exactly those two blocks are excited gives a tensor product of boundary actions. The two boundary maps are injective, so their tensor product is injective on the complete crossing-Pauli domain, including strings with identity gaps. Different block pairs occupy different excitation sectors. Thus all genuine crossing coefficients of a product-state eigenoperator vanish, and the remaining one-block equations give
\begin{equation}\label{eq:productkernel}
 \ker S_G=\spanop_{\C}\{H_1,\ldots,H_m\}.
\end{equation}
This is not an assumption that decoupled blocks remove crossing operators: the projection proves it. On a ring, at least three blocks are needed so that different boundaries correspond to different unordered pairs of excited blocks.

For arbitrary-pair operators, define $U_j$ using the centered actions of \emph{all} one-site Pauli operators in block $j$. The same kernel premise gives $\dim U_j=3b_j$: a one-body eigenoperator cannot be proportional to a Hamiltonian with a genuine two-body term. Every unordered block pair, including a remote one, has its own two-excitation sector. Tensor-product injectivity again removes every cross-block pair. Hence \eqref{eq:productkernel} remains valid in this enlarged domain.

\subsection{Energy denominators exceed the repair rank}
Add weak nearest-neighbor links,
\begin{equation}\label{eq:weaklinks}
 H(\epsilon)=\sum_jH_j+\epsilon\sum_{j\sim j+1}X_{j,\mathrm R}X_{j+1,\mathrm L}.
\end{equation}
For each fixed finite tiling the ground state remains nondegenerate and analytic for sufficiently small $\epsilon$. Consider neighboring blocks with excitation energies $x_a,y_b>0$ and end transition amplitudes $u_a,v_b\ne0$. The two-block excited part of the first ground-vector derivative is
\begin{equation}\label{eq:groundresponse}
 g_1(a,b)=-\frac{u_av_b}{x_a+y_b}.
\end{equation}
A zero-order kernel vector $K_0=\sum_j\alpha_jH_j$ therefore requires a first-order correction canceling
\begin{equation}\label{eq:relative}
 -\frac{\alpha_Lx_a+\alpha_Ry_b}{x_a+y_b}u_av_b.
\end{equation}
The common coefficient has the allowed lift supplied by the weak-link term itself. The relative coefficient is proportional to $\alpha_L-\alpha_R$ times
\begin{equation}\label{eq:W}
 W_{ab}=\frac{x_a-y_b}{x_a+y_b}u_av_b.
\end{equation}

For a fixed boundary, abbreviate the facing spaces by $B_L^a=B_{j,\mathrm R}^a$ and $B_R^a=B_{j+1,\mathrm L}^a$. For support length $r$, the two-block response of any local correction lies in
\begin{equation}\label{eq:repair}
 \mathcal C_r=\sum_{a=1}^{r-1}B_L^a\otimes B_R^{r-a}.
\end{equation}
Splitting this sum at $c$ and using the nested spaces in \eqref{eq:boundarydim} bounds its Schmidt rank by $(4^c-1)+(4^{r-c-1}-1)$. Optimizing gives
\begin{equation}\label{eq:Rr}
 R_r=4^{\lfloor(r-1)/2\rfloor}+4^{\lceil(r-1)/2\rceil}-2.
\end{equation}
In particular $R_2=3$ and $R_3=6$. The consecutive-triple repair space has dimension $81$ but maximum Schmidt rank six; these are different quantities. For arbitrary pairs the repair lies in $U_L\otimes U_R$ and has Schmidt rank at most $30$ for the nine-/ten-spin blocks.

The response \eqref{eq:W} has larger rank. For any even $k$ and distinct positive $x_1,\ldots,x_k$ and $y_1,\ldots,y_k$,
\begin{equation}\label{eq:cauchy}
 \begin{aligned}
 &\det\left[\frac{x_a-y_b}{x_a+y_b}\right]_{a,b=1}^k\\
 &\quad=2^{k-1}\left(\prod_a x_a+\prod_b y_b\right)\\
 &\qquad\times\det\left[\frac1{x_a+y_b}\right]_{a,b=1}^k\ne0.
 \end{aligned}
\end{equation}
To see the factor, apply the determinant lemma to $\boldsymbol1\boldsymbol1^{\mathsf T}-2C\diag(y)$, where $C_{ab}=1/(x_a+y_b)$, and use the rational interpolation identity
\[
 1-\sum_b\frac{(C^{-1}\boldsymbol1)_b}{t+y_b}
   =\frac{\prod_a(t-x_a)}{\prod_b(t+y_b)}.
\]
The Cauchy determinant is nonzero because the energies are distinct within each block. The spectra of the two blocks may coincide. Even parity is essential: an odd minor can vanish when the spectra coincide.

Choosing $k=4$ for pairs, $k=8$ for triples, and $k=32$ for arbitrary pairs makes the response rank exceed the repair budget. The certificates in Table~\ref{tab:seeds} provide the needed nonzero transitions. Equation~\eqref{eq:relative} is therefore compatible with a local correction only if $\alpha_L=\alpha_R$. Every bridge imposes this equality, leaving one common coefficient on the connected tiling.

\subsection{From a first-order obstruction to a finite-temperature theorem}
A first-order obstruction alone does not establish the rank at a nonzero link strength. The following finite-dimensional statement supplies the required bridge.

\begin{lemma}[Analytic rank lifting]\label{lem:ranklift}
Let $S(\epsilon):\C^M\to\C^d$ be analytic near zero, with $\dim\ker S(0)=m$. Suppose $S(\epsilon)h(\epsilon)=0$ for an analytic vector with $h(0)\ne0$. If
\[
 \mathfrak D=\pi S'(0)|_{\ker S(0)}:
 \ker S(0)\longrightarrow\operatorname{coker}S(0)
\]
has rank $m-1$, then $\rank S(\epsilon)=M-1$ for all sufficiently small nonzero real $\epsilon$.
\end{lemma}
\begin{proof}
Choose a complement to $\ker S(0)$ and split the codomain into $\operatorname{ran}S(0)$ and a complement. The corresponding block matrix has an invertible $(M-m)$-block $A(\epsilon)$; its other three blocks vanish at zero. Eliminating $A(\epsilon)$ leaves a Schur complement
\[
 F(\epsilon)=\epsilon\mathfrak D+O(\epsilon^2),
\]
since the eliminated product is second order. A nonzero $(m-1)$-minor of $\mathfrak D$ therefore gives an $(M-1)$-minor of $S(\epsilon)$ with nonzero leading coefficient at order $\epsilon^{m-1}$. It stays nonzero on a sufficiently small punctured interval. The nonzero analytic kernel vector gives the matching upper rank bound.
\end{proof}

Here the product-kernel calculation gives $m$ block-energy directions. The separated two-block sectors show that $\ker\mathfrak D$ contains only their common-coefficient line; differentiating the exact relation $S(\epsilon)h(\epsilon)=0$, supplied by $H(\epsilon)$ itself, shows that this line is present. Lemma~\ref{lem:ranklift} therefore proves \eqref{eq:complexkernel} for an actual coupled Hamiltonian, rather than only for a formal series.

Apply Lemma~\ref{lem:transfer} to this witness. At the pure ground projector the stationarity map has its maximal possible rank, $\dim\cV-1$. Since
\[
 e^{-t(H-E_0I)}\longrightarrow |g\rangle\langle g|\quad(t\longrightarrow\infty),
\]
the same maximal minor is nonzero at some finite $t$. Rescaling $H$ by $t/\beta$ supplies a witness for any prescribed $\beta>0$. Matrix entries of $E_{e^{-\beta H}}$ are real analytic in the energy coefficients. A nonzero analytic minor has a zero set of measure zero and empty interior. This is the familiar witness-to-genericity argument of Ref.~\citep{QiRanard2019}; the weak-link construction supplies its otherwise missing witness for every retained length.

For pair support, the nine-/ten-spin triple certificates also suffice: restricting a complex kernel to the pair-operator subspace leaves exactly the Hamiltonian line, and the certified end transitions still exceed four. Thus block lengths $6,7,9,10$ are available. The six consecutive lengths $12,\ldots,17$ have two-block decompositions
\[
 (6+6,\ 6+7,\ 7+7,\ 6+9,\ 6+10,\ 7+10).
\]
Adding six proves representability of every $N\ge12$. For rings, $18,\ldots,23$ have at least three blocks, using respectively
\[
 \begin{gathered}
 6+6+6,\quad6+6+7,\quad6+7+7,\\
 7+7+7,\quad6+6+10,\quad6+7+10;
 \end{gathered}
\]
again add six. Every $N\ge72$ is a sum of nines and tens, with at least three blocks. The cycle construction uses the same coefficient-locking proof because distinct boundaries have distinct unordered two-block sectors. Finally, a spanning-path energy family contains the chain witness as a parameter point. The same analytic minor is nonzero in the larger coefficient space, proving the energy-graph extension in \eqref{eq:allpairs}. This proves Theorem~\ref{thm:generic}.

The weak-link strength may shrink with the number of blocks. No uniform conditioning, approximate-state exclusion radius, or mixing-time lower bound follows. For general fixed support length $r$, \eqref{eq:Rr} gives a conditional finite-seed theorem; the required seed existence has been discharged here only for $r=2,3$. Appendix~\ref{app:threebody} gives an additional reason not to extrapolate signed rigidity to arbitrary nongeometric body order.

The theorem is an exact, finite-size statement. At $\beta=0$, unital local noise has the maximally mixed state as a fixed point, so the kernel is much larger. This is compatible with maximal rank at each fixed $\beta>0$: a nonzero minor can approach zero as $\beta\downarrow0$. Neither the genericity argument nor the seed certificates provide a lower singular-value bound uniform in temperature or size.

\section{What a single proper subsystem can preserve}\label{sec:proper}
Theorem~\ref{thm:generic} concerns a sum of maps on overlapping regions. We now isolate a different obstruction, on one proper subsystem, and then construct cases where that obstruction holds everywhere without preventing a distributed sampler.

\subsection{A Hamiltonian closure test from no-disturbance structure}
For a bipartition $A\mid E$, write the canonical decomposition
\begin{equation}\label{eq:decomposition}
 H=H_A\otimes I+I\otimes H_E+\sum_\alpha A_\alpha\otimes B_\alpha,
\end{equation}
with independent traceless Hermitian $B_\alpha$. Let $\cN_H(A)$ be the unital $*$-algebra generated by the $A_\alpha$ and closed under commutation with $H_A$. It is enough to generate it using $\ad_{H_A}^{n}(A_\alpha)$ for $0\le n<d_A^2$, by finite-dimensional Cayley--Hamilton.

\begin{lemma}[Full interaction closure implies trivial preservation]\label{lem:closure}
If $\cN_H(A)=\End(\mathcal H_A)$, the only channel $\Phi_A$ satisfying
\[
 (\Phi_A\otimes\id_E)(\rho_\beta(H))=\rho_\beta(H)
\]
is the identity, for every finite $\beta>0$. Consequently the only stationary GKSL generator confined to $A$, including an arbitrary $A$-supported coherent term, is zero.
\end{lemma}
\begin{proof}
A preserving channel fixes the positive conditional operators $\Tr_E[\rho_{AE}(I\otimes M_b)]$ for an informationally complete environment POVM $\{M_b\}$. Normalizing their nonzero traces gives a family of states, and linearity recovers the original conditional operators. Apply the Koashi--Imoto/fixed-state decomposition \citep{Koashi2002,Hayden2004}; the latter reference gives the needed channel structure in Appendix~A, Theorem~10 and Proposition~11. Since $\rho_{AE}$ and its marginal are faithful, it gives block coordinates in which
\begin{equation}\label{eq:KI}
 \rho_{AE}=\bigoplus_j R_{J_jE}\otimes\tau_{K_j},\qquad
 L_\mu=\bigoplus_j I_{J_j}\otimes\ell_{\mu j}
\end{equation}
for Kraus operators of the preserving channel. Because the state is faithful, its logarithm is defined on every block and $\log(R\otimes\tau)=\log R\otimes I+I\otimes\log\tau$. In $H=-\beta^{-1}\log\rho_{AE}$ up to a scalar, expansion against traceless environment operators therefore places all interaction coefficients in
$\mathcal A=\bigoplus_j\End(J_j)\otimes I_{K_j}$. Taking the normalized partial trace over $E$ writes the local Hamiltonian blockwise as $h_j\otimes I+I\otimes F_j$. Thus $\mathcal A$ is invariant under $\ad_{H_A}$, and $\cN_H(A)\subseteq\mathcal A$. Full closure forces one block with no nontrivial multiplicity factor. The Kraus operators are scalar and the channel is identity. For a stationary local generator, every channel $e^{t\cL_A}$ preserves the target; it must therefore be identity for all $t\ge0$, so $\cL_A=0$.
\end{proof}
This is a useful Hamiltonian formulation of prior no-disturbance structure, not a replacement for that theory. In particular, the actual Gibbs marginal generally differs from the isolated local Gibbs state. No equality between those states has been used. We need only the full-closure implication, not a classification of every possible multiplicity channel.

\begin{proposition}[Proper-subsystem rigidity of the two stars]\label{prop:stars}
For
\begin{equation}\label{eq:starH}
 \begin{aligned}
 H_3&=15D_{13}+7D_{23},\\
 H_4&=15D_{13}+7D_{23}+D_{34},\\
 D_{ij}&=\sum_{\alpha=x,y,z}\sigma_i^\alpha\sigma_j^\alpha,
 \end{aligned}
\end{equation}
the only Gibbs-preserving channel on any one nonempty proper subsystem is identity, at every finite $\beta>0$. There are six such subsystems for $H_3$ and fourteen for $H_4$.
\end{proposition}
\begin{proof}
Both graphs are stars with center $3$ and distinct nonzero leaf couplings. If $A$ excludes the center, its interaction coefficients include
\[
 W_1^\alpha=\sum_{j\in A}g_j\sigma_j^\alpha.
\]
Commutators generate $W_n^\alpha=\sum_jg_j^n\sigma_j^\alpha$ for positive $n$, since $[W_m^x,W_n^y]=2iW_{m+n}^z$, with cyclic analogues. The matrix of powers $g_j^n$, $1\le n\le|A|$, is invertible for distinct nonzero $g_j$. It isolates every leaf Pauli and hence generates the full matrix algebra on $A$.

If $A$ includes the center, its nonempty complement contains a leaf, whose interaction supplies all three center Paulis. For the included leaves write $H_A=\sum_\alpha W_1^\alpha\sigma_3^\alpha$. Then
\begin{equation}\label{eq:centerclosure}
 [H_A,X_3]=2i(W_1^zY_3-W_1^yZ_3).
\end{equation}
The center twirl $T\mapsto(T+X_3TX_3+Y_3TY_3+Z_3TZ_3)/4$ preserves the generated algebra. Applying it after multiplying \eqref{eq:centerclosure} by $Y_3$ or $Z_3$ extracts $W_1^z$ and $W_1^y$; another center commutator extracts $W_1^x$. Vandermonde separation again isolates all included leaves. The center and leaf Paulis generate $\End(\mathcal H_A)$.

For the four-spin couplings $15,7,1$, the degree-$1,2,3$ determinant is $-70560$; the possible two-leaf determinants are $-840,-210,-42$. Thus the separation has no repeated- or zero-coupling exception in either example. Lemma~\ref{lem:closure} completes the proof.
\end{proof}

The same proof works for any finite Heisenberg star with pairwise distinct nonzero leaf couplings. The special values in \eqref{eq:starH} are needed for the sampling certificates below, not for the algebraic rigidity mechanism.

\begin{lemma}[Openness of single-region rigidity]\label{lem:rigidityopen}
For a fixed subsystem $A$, the states whose only $A$-supported preserving channel is identity form a relatively open set in the state space. Consequently, rigidity on every proper subsystem persists on a neighborhood in a fixed finite system.
\end{lemma}
\begin{proof}
In canonical finite-dimensional coordinates, the cone $\mathcal G_A$ of local GKSL generators is closed: its GKS matrix is positive semidefinite and its coherent coordinate is unrestricted. Intersect the cone with the unit sphere for the Hilbert--Schmidt induced norm of the lifted map. This set is compact. If $\rho_0$ is rigid, no element $L$ of this set fixes $\rho_0$, since otherwise every $e^{tL}$ would be a preserving channel and rigidity would force $L=0$. Hence
\[
 m_A=\min_{L\in\mathcal G_A,\,\|L\|=1}\|L(\rho_0)\|_{\HS}>0.
\]
For $\|\rho-\rho_0\|_{\HS}<m_A$, the same maps have nonzero defect by the triangle inequality. A nonidentity preserving channel would give the nonzero local GKSL generator $\Phi_A-\Id$ and, after normalization, a contradiction. Intersect these neighborhoods over the finitely many proper regions.
\end{proof}
This compactness argument supplies existence of a rigidity neighborhood, not the numerical radius of any sampling neighborhood.

\subsection{A positive local defect witness, and its limitation}\label{sec:moment}
A useful way to quantify a proper-subsystem obstruction starts from a faithful state $\rho_{AE}$, its marginal $r=\Tr_E\rho$, and Hermitian environment observables $B_a$. Define
\begin{equation}\label{eq:moments}
 \begin{aligned}
 Q_a&=\Tr_E[\rho(I\otimes B_a)],\quad X_a=r^{-1}Q_a,\\
 W&=\sum_a\bigl[X_aX_a^\dagger\otimes I\\
 &\qquad -(X_a+X_a^\dagger)\otimes B_a\bigr].
 \end{aligned}
\end{equation}
Although $Q_a$ is Hermitian, $X_a$ need not be. For any local generator \eqref{eq:gksl}, direct expansion gives
\begin{equation}\label{eq:positivewitness}
 \Tr W(\cL_A\otimes\id)(\rho)
 =\sum_{a,\mu}\Tr r\,[L_\mu,X_a^\dagger]^\dagger[L_\mu,X_a^\dagger]\ge0.
\end{equation}
The local coherent term cancels without a bound on $K$ and without assuming marginal stationarity. Since $\Phi_A-\Id$ is GKSL with the channel's Kraus operators as jumps, the same identity applies to finite-channel defects.

The mechanism is the inverse-state quadratic form already present in quantum $\chi^2$ geometry \citep[Eq.~(7) and Theorem~4]{Temme2010}. In fact, for $F=\sum_a\Tr(Q_ar^{-1}Q_a)$,
\[
 dF=\sum_a\Tr\bigl[(X_a+X_a^\dagger)dQ_a-X_aX_a^\dagger dr\bigr].
\]
Thus $W$ is the negative gradient paired with the full-state variation. Substituting a GKSL variation yields \eqref{eq:positivewitness}; simultaneous unitary invariance explains the coherent cancellation. This identifies a reduction to an established metric mechanism, not a claim that Ref.~\citep{Temme2010} prints this exact observable. For a finite channel the identity is an algebraic statement about $\Phi-\Id$, not an equality to the finite difference of the nonlinear functional $F$.

The ordering $X_aX_a^\dagger$ and the commutator with $X_a^\dagger$ are essential. Even with that ordering, a zero witness does not by itself imply full stationarity: the marginal still has to be preserved. More importantly here, $W$ is nonnegative on defects from its designated subsystem only. A term on an overlapping region need not have the same sign. The samplers below demonstrate this distinction exactly, and Section~\ref{sec:witness} rules out repairing it by a different common Hermitian linear witness in the certified neighborhoods.

\section{A transparent two-edge exact sampler}\label{sec:three}
\begin{theorem}[Three-spin sampling despite proper-subsystem rigidity]\label{thm:three}
For $H_3$ in \eqref{eq:starH} and
\begin{equation}\label{eq:beta3}
 0<\beta\le\beta_3:=\tfrac12\log(101/100),
\end{equation}
there are two explicitly specified channels on edges $13$ and $23$, each with nonzero Gibbs defect, whose sum-minus-two-identities is a primitive exact Gibbs sampler. At unit edge rates its noise-only semigroup satisfies
\begin{equation}\label{eq:mix3}
 \norm{e^{t\cL_3}(\sigma)-\rho_\beta(H_3)}_1
 \le2\left(1-\frac{e^{-2}}2\right)^{\lfloor t\rfloor}
\end{equation}
for every state $\sigma$ and $t\ge0$. Proposition~\ref{prop:stars} applies to the same target, so no nonidentity channel on any one proper subsystem preserves it.
\end{theorem}

\subsection{Actual Gibbs coefficients}
The choice of couplings has an algebraic convenience: $15^2-15\cdot7+7^2=13^2$, so the three-spin spectrum is integral. The extra coupling $1$ in $H_4$ makes that example connected while keeping the leaf couplings distinct. These are certificate choices, not optimized physical parameters.

The energies of $H_3$ are $22,4,-48$, with multiplicities $4,2,2$. Let $q=e^{2\beta}$ and define
\begin{align}\label{eq:polycoeff}
 D(q)&=39(4+2q^9+2q^{35}),\nonumber\\
 U(q)&=4(13+5q^9-18q^{35}),\nonumber\\
 V(q)&=4(13-7q^9-6q^{35}),\nonumber\\
 W_0(q)&=2(26-35q^9+9q^{35}),\\
 c_{13}&=U/D,\qquad c_{23}=V/D,\qquad c_{12}=W_0/D.\nonumber
\end{align}
The spectral projectors, or direct polynomial interpolation in $H_3$, give
\begin{equation}\label{eq:rho3}
 \rho_\beta(H_3)=\frac18\left(I+c_{12}D_{12}+c_{13}D_{13}+c_{23}D_{23}\right).
\end{equation}
The relative Boltzmann weights are $1,q^9,q^{35}$. Consequently the endpoint $q=101/100$ is an exact rational target; this is not a rational approximation to its Gibbs state. There $c_{12}\simeq0.00267445686414$, $c_{13}\simeq-0.0799360313790$, and $c_{23}\simeq-0.0358771043160$. These decimals are only orientation; all accepted inequalities use the polynomials.

\subsection{Replacement plus transfer}
Set
\begin{equation}\label{eq:adt}
 a=2c_{13},\qquad d=2c_{23},\qquad \theta=2c_{12}/c_{23}.
\end{equation}
In the local tensor order $(1,3)$ define
\begin{equation}\label{eq:phi3}
 \Phi_{13}(X)=\Tr(X)\frac{I+aD_{13}}4
       +\frac\theta4\sum_\alpha\Tr[(I\otimes\sigma_\alpha)X]
                                      (\sigma_\alpha\otimes I).
\end{equation}
The other channel is the replacement
\begin{equation}\label{eq:reset3}
 R_{23}(X)=\Tr(X)\frac{I+dD_{23}}4.
\end{equation}
Use spectator identities when these maps act on the full system, and denote the lifts by $A$ and $B$. Straight Pauli algebra gives
\begin{align}\label{eq:opposite}
 (A-\Id)(\rho_\beta)&=\frac18(c_{13}D_{13}+c_{12}D_{12}-c_{23}D_{23}),\nonumber\\
 (B-\Id)(\rho_\beta)&=-(A-\Id)(\rho_\beta).
\end{align}
All three correlations have nonzero sign in the interval: $c_{12}>0$ and $c_{13},c_{23}<0$. Thus $\cL_3=A+B-2\Id$ is stationary with two individually nonstationary terms. If $\{L_\mu\}$ are Kraus operators of a trace-preserving channel, then $\sum_\mu\cD_{L_\mu}=\Phi-\Id$. The locality of the maps therefore gives actual edge-supported GKSL jumps, once complete positivity is checked.

Figure~\ref{fig:defects} illustrates these opposite defects at the exact rational endpoint. The construction solves three coefficient equations. The transfer coefficient $\theta$ is distinct from the semigroup time $t$. Its mechanism is not a general principle of cancellation newly introduced here; that principle is already explicit in Ref.~\citep[Example~IV.3]{Liu2026}. The issue is whether the particular solution is positive on a source-bound noncommuting Gibbs target and coexists with Proposition~\ref{prop:stars}.

\begin{figure}[tbp]
\centering
\includegraphics[width=\columnwidth]{figures/defect_cancellation.pdf}
\caption{Distributed cancellation at $q=101/100$. The bars show $\Tr[P(A-\Id)(\rho_\beta)]$ and $\Tr[P(B-\Id)(\rho_\beta)]$ for the three displayed Pauli words $P$. The smallest displayed magnitude is $c_{12}\simeq0.00267446$; it is not zero. The same coefficients apply to the $Y$ and $Z$ axes. Each local defect is nonzero; their sum is exactly zero by \eqref{eq:opposite}, marked by black diamonds. Bar lengths are decimal renderings of the exact rational endpoint coefficients, not a numerical stationarity test.}\label{fig:defects}
\end{figure}

\subsection{Complete positivity on the whole interval}
Put $b=-\theta$. Conjugation of the transposed input-center factor of $J(\Phi_{13})$ by $\sigma_y$ converts it, up to tensor-factor order, to
\begin{equation}\label{eq:choistar}
 \frac14 I_2\otimes\bigl(I_8+aD_{12}+bD_{13}\bigr).
\end{equation}
The minus sign in $b=-\theta$ comes from this input transpose. The three eigenvalues of the bracket are
\begin{equation}\label{eq:choieigs}
 \begin{gathered}
 1+a+b\ (4\text{-fold}),\\
 1-a-b\pm2\sqrt{a^2-ab+b^2}\ (2\text{-fold each}).
 \end{gathered}
\end{equation}
For the reset, positivity is equivalent to $-1\le d\le1/3$.

Here is an elementary uniform certificate for the actual coefficients. Define
\begin{align}
 V_1(q)&=52\sum_{k=0}^{8}q^k+24\sum_{k=9}^{34}q^k,\nonumber\\
 W_2(q)&=52\sum_{k=0}^{8}(k+1)q^k
                +18\sum_{k=9}^{33}(34-k)q^k.\label{eq:reduced}
\end{align}
Direct polynomial division gives $-V=(q-1)V_1$ and $W_0=(q-1)^2W_2$. For $1<q\le101/100$,
\[
 \begin{gathered}
 V_1\ge1092,\qquad8190\le W_2<9500,\\
 1<q^9\le q^{35},\\
 q^9<11/10,\qquad q^{35}<71/50.
 \end{gathered}
\]
The two upper power bounds and $W_2(101/100)<9500$ are exact rational inequalities. Monotonicity follows from the positive coefficients. Substitution in \eqref{eq:polycoeff} proves
\begin{equation}\label{eq:box}
 -\tfrac15<a,d<0,\qquad
 0<b=\frac{2(q-1)W_2}{V_1}<\tfrac15.
\end{equation}
For example, $D/5+2U=(676+278q^9-642q^{35})/5>0$, and
$D/5+2V=(676-202q^9-162q^{35})/5>0$.

Now $a^2-ab+b^2<3/25<(19/50)^2$ and $1-a-b>4/5$. Equations~\eqref{eq:choistar}--\eqref{eq:box} imply the strict unnormalized Choi floors
\begin{equation}\label{eq:choifloors3}
 J(\Phi_{13})\succ I_{16}/100,\qquad J(R_{23})\succ I_{16}/5.
\end{equation}
Trace preservation follows directly from \eqref{eq:phi3}--\eqref{eq:reset3}. This proves positivity over the entire interval, not just at the rational endpoint. The retained interval certificate and selected imported Lean modules also bind these inequalities to literal matrix-unit Choi matrices; their limits are stated in Section~\ref{sec:verification}.

\subsection{An ordered word proves convergence}
On every complex full-system matrix $X$, the composition in the order ``$B$ first, then $A$'' satisfies
\begin{equation}\label{eq:AB}
 AB(X)=\Tr(X)\frac{I+aD_{13}+\theta dD_{12}}8.
\end{equation}
This is a full-system replacement channel even though neither elementary channel is global. Its replacement state need not equal the Gibbs target: forgetting the input, together with the separate stationarity identity, is enough for convergence. Reversing the order does not erase the input. Expanding the noise-only semigroup at unit time gives
\begin{equation}\label{eq:poisson3}
 e^{\cL_3}=e^{-2}\sum_{n=0}^{\infty}\frac{(A+B)^n}{n!}.
\end{equation}
The word $AB$ has weight $p=e^{-2}/2$. All other words are channels, so
$e^{\cL_3}=p\mathcal R+(1-p)\Psi$ for a replacement $\mathcal R$ and a channel $\Psi$. A replacement annihilates differences of states, while channels contract their trace norm. Iteration, with the fractional time handled by semigroup contractivity, proves \eqref{eq:mix3}. The target is faithful and stationary, so convergence establishes uniqueness and primitivity. This completes the proof of Theorem~\ref{thm:three}.

No inference from a spectral gap or normality is needed. As an additional finite check, the generator has characteristic polynomial $z(z+1)^6(z+2)^{57}$, and at the endpoint the $-2$ eigenspace has nontrivial size-two Jordan blocks. The replacement argument is insensitive to that nonnormality. Adding a coherent commutator with $H_3$ preserves stationarity, but the displayed spectrum and contraction coefficient belong only to the noise-only generator.

\subsection{A quantitative target neighborhood}\label{sec:threeball}
At the rational endpoint, the combined two-edge signed evaluation map is onto the $63$-dimensional traceless Hermitian space. Appendix~\ref{app:threeball} gives an explicit right inverse, including its normalization. Correcting the channels with that inverse shows that every Hermitian trace-one target satisfying
\begin{equation}\label{eq:ball3}
 \norm{\rho-\rho_{\beta_3}(H_3)}_{\HS}\le10^{-5}
\end{equation}
is a faithful state with a target-dependent primitive two-edge sampler. The corrected Choi matrices remain strictly above $I_{16}/250$, and a conservative uniform bound is
\begin{equation}\label{eq:mix3ball}
 \norm{e^{t\cL_\rho}(\sigma)-\rho}_1
 \le2\left(1-\frac{2}{15625e^2}\right)^{\lfloor t\rfloor}.
\end{equation}
By Lemma~\ref{lem:rigidityopen}, complete proper-subsystem rigidity persists in an open neighborhood of the central target, but no claim assigns it the entire numerical radius in \eqref{eq:ball3}. The intersection gives an open coexistence family. This distinction becomes especially useful in the connected four-spin construction.

\section{A connected four-spin strict-edge sampler}\label{sec:four}
The three-spin construction does not extend by attaching a maximally mixed spectator: that product target loses the operator-Schmidt ranks used below. We instead start from a specified genuinely connected Hamiltonian,
\begin{equation}\label{eq:H4target}
 \begin{gathered}
 H_*=15D_{13}+7D_{23}+D_{34},\\
 \beta_*=1/200,\\
 \rho_*=e^{-H_*/200}/\Tr e^{-H_*/200},
 \end{gathered}
\end{equation}
and keep only the three original energy edges $\mathcal E=(13,23,34)$. This is a star with center $3$, not a four-site path.

\begin{theorem}[Connected four-spin sampling and openness]\label{thm:four}
Every Hermitian trace-one matrix with
\begin{equation}\label{eq:ball4}
 \norm{\rho-\rho_*}_{\HS}\le10^{-12}
\end{equation}
is a faithful state and has three explicitly specified edge channels $\Phi_e^\rho$ such that
\begin{equation}\label{eq:fourconclusion}
 J(\Phi_e^\rho)\succ I_{16}/125,\qquad
 \cL_\rho=\sum_{e\in\mathcal E}(\Phi_e^\rho-\Id),\qquad
 \cL_\rho(\rho)=0.
\end{equation}
At unit edge rates this noise-only generator is primitive, with
\begin{equation}\label{eq:mix4}
 \norm{e^{t\cL_\rho}(\sigma)-\rho}_1
 \le2\left[1-e^{-3}(4/125)^3\right]^{\lfloor t\rfloor}
\end{equation}
for every initial state. Every preserving channel on any one- or two-site subset is identity throughout \eqref{eq:ball4}; each displayed edge defect is therefore nonzero. At the central Gibbs target, all fourteen proper subsystems are rigid, by Proposition~\ref{prop:stars}. Full fourteen-subsystem rigidity and sampling coexist on an open neighborhood, but its radius is not identified with $10^{-12}$.
\end{theorem}
The proof has finite exact inequalities and analytic correction steps. The final maps are defined using the true Gibbs state; their coefficients need not be rational. A small numerical residual is not accepted as stationarity.

\subsection{Rational starting maps and a source enclosure}
For each edge use a trace-preserving Pauli-transfer map with eight parameters:
\begin{align}\label{eq:eightparams}
 \Phi_e^0(I)&=I+a_e\sum_j\sigma_j\otimes\sigma_j,\nonumber\\
 \Phi_e^0(\sigma_i\otimes I)&=b_e\sigma_i\otimes I+c_e I\otimes\sigma_i,\nonumber\\
 \Phi_e^0(I\otimes\sigma_i)&=d_e\sigma_i\otimes I+e_e I\otimes\sigma_i,\\
 \Phi_e^0(\sigma_i\otimes\sigma_j)&=h_e\sigma_i\otimes\sigma_j+k_e\sigma_j\otimes\sigma_i
                  +g_e\delta_{ij}\sum_\ell\sigma_\ell\otimes\sigma_\ell.\nonumber
\end{align}
The eight-parameter form is only a positive starting ansatz; the exact correction below uses the complete local transfer space and need not preserve this ansatz. The $24$ dyadic parameters, all with denominator $2^{44}$, are printed in Appendix~\ref{app:fourdata}. Exact rational LDL factorizations of the full matrix-unit Choi matrices certify
\begin{equation}\label{eq:baselinefloor}
 J(\Phi_e^0)\succ(9/1000)I_{16}.
\end{equation}
These maps are \emph{not} stationary. Define $\cL_0=\sum_e(\Phi_e^0-\Id)$.

To bind their residual to \eqref{eq:H4target}, set $a_0=69/200$, so $\norm{H_*/200}\le a_0$, and use
\begin{equation}\label{eq:taylor}
 \begin{gathered}
 P_{40}=\sum_{k=0}^{40}\frac{(-H_*/200)^k}{k!},\\
 \widehat\rho=P_{40}/\Tr P_{40},\\
 \tau=\frac{a_0^{41}}{41!(1-a_0/42)}.
 \end{gathered}
\end{equation}
Then $\norm{e^{-H_*/200}-P_{40}}\le\tau$. The lower bound
$e^{-H_*/200}\succeq(1-a_0)I$, positivity of $P_{40}$, and normalization give
\begin{equation}\label{eq:eta}
 \norm{\rho_*-\widehat\rho}_1\le\frac{2\tau}{1-a_0}
 <1.035\times10^{-68}.
\end{equation}
The exact fraction is used in the certificates. The rational array represents $\widehat\rho$, not the transcendental target. Two separate integer implementations reconstruct all $256$ Pauli coefficients and agree exactly. The recurrence
\[
 Q_0=S_0=I,\quad Q_k=-H_*Q_{k-1},\quad
 S_k=200kS_{k-1}+Q_k
\]
gives $S_{40}=200^{40}40!P_{40}$ without floating arithmetic.

For $r_s=\Tr(P_s\rho)$, one has $\rho=\frac1{16}\sum_sr_sP_s$ and $\norm{r}_2=4\norm{\rho}_{\HS}$. Let $b(\rho)$ be the $255$ nonidentity Pauli coefficients of $\cL_0(\rho)$. Exact residual reconstruction, including \eqref{eq:eta}, proves
\begin{equation}\label{eq:residual4}
 \norm{b(\rho_*)}_2<10^{-12}.
\end{equation}
The proxy's coefficient $\ell^1$ residual is approximately $9.3976652203491\times10^{-14}$, and the independent implementation proves $\norm{\cL_0(\rho_*)}_1<10^{-13}$. We retain the weaker bound \eqref{eq:residual4} for the neighborhood proof. Separately, an exact scalar exponential bound gives
\begin{equation}\label{eq:faithful4}
 \rho_*\succeq e^{-69/100}I_{16}/16\succ I_{16}/32.
\end{equation}

\subsection{Three operator-Schmidt inverses span every defect}
For an oriented edge $e$, reshape the Pauli coefficient vector into $C_e(\rho)\in\R^{16\times16}$, with the edge word indexing the row and the complement word indexing the column. The complementary sites are ordered increasingly. For a local map $T(P_v)=\sum_u x_{uv}P_u$, the global output coefficients are $\sum_vx_{uv}(C_e)_{vo}$.

The compact certificate contains three dyadic matrices $B_e$, with denominator $2^{20}$, satisfying source-enclosed inequalities
\begin{equation}\label{eq:inversecert}
 \norm{B_e}_F<12500000,\qquad
 \norm{C_e(\rho_*)^{\mathsf T}B_e-I}_F<10^{-5}.
\end{equation}
The Neumann criterion therefore yields
\begin{equation}\label{eq:Kbound}
 \norm{C_e(\rho_*)^{-\mathsf T}}<K,\qquad K=13000000.
\end{equation}
The dyadic witness is used to certify the inverse, not substituted for it in the final map.

Assign each nonidentity global output word to the first edge in the order $13,23,34$ on which it has a nonidentity local factor. Every such word is assigned exactly once. For each edge and each nonzero local output word $u$, collect the assigned complement coefficients in a vector $y_{e,u}$, with zero entries for words assigned elsewhere. Set the local transfer row, viewed as a column, to
\begin{equation}\label{eq:rightinverse4}
 t_{e,u}=C_e(\rho)^{-\mathsf T}y_{e,u},\qquad t_{e,0}=0.
\end{equation}
This defines a right inverse $R_\rho$ of the complete signed defect evaluation in Pauli coefficient coordinates. The zero output row enforces trace annihilation. The construction gives the desired output because $C_e^{\mathsf T}t_{e,u}=y_{e,u}$, including zero entries that prevent unwanted contributions. Since the assignments are disjoint,
\begin{equation}\label{eq:Rnorm}
 \norm{R_\rho y}_{\rm pair}
 \le\max_e\norm{C_e(\rho)^{-\mathsf T}}\,\norm{y}_2,
\end{equation}
where $\norm{T}_{\rm pair}^2=\sum_e\norm{x(T_e)}_F^2$. There is no extra factor counting edges or output words.

In the Choi convention \eqref{eq:choi}, Pauli orthogonality gives
\begin{equation}\label{eq:choiisometry}
 J(T)=\tfrac14\sum_{u,v}x_{uv}P_v^{\mathsf T}\otimes P_u,
 \qquad \norm{J(T)}_{\HS}=\norm{x(T)}_F.
\end{equation}
Thus the same norm controls complete positivity under correction. In particular, the signed evaluation image is all $255$ traceless Hermitian directions; this is a finite four-spin fact, not a scalable surjectivity claim.

\subsection{An exact correction, uniform on the target ball}
To evaluate the sampler at a given target, first form the three correlation matrices $C_e(\rho)$ and the baseline residual $b(\rho)$. Assign the desired output coefficients by the fixed edge order and solve the linear systems in \eqref{eq:rightinverse4}. Subtract this signed correction from the baseline maps. Equivalently, define the final channels by
\begin{equation}\label{eq:exactcorrection}
 \Phi_e^\rho=\Phi_e^0+\Delta_{\rho,e},\qquad
 \Delta_\rho=-R_\rho b(\rho).
\end{equation}
This is an exact finite-matrix definition. The true inverse in \eqref{eq:rightinverse4} makes $\sum_e\Delta_{\rho,e}(\rho)=-\cL_0(\rho)$ identically. The remaining issue is its size.

If $\delta=\norm{\rho-\rho_*}_{\HS}$, reshuffling preserves the coefficient Frobenius norm and gives
\[
 \norm{C_e(\rho)-C_e(\rho_*)}_F=4\delta.
\]
Consequently
\begin{equation}\label{eq:inverseball}
 \norm{C_e(\rho)^{-\mathsf T}}<\frac{K}{1-4K\delta}.
\end{equation}
For Hermitian inputs, each lifted channel has Hilbert--Schmidt induced norm at most four, by trace-norm contraction in dimension sixteen. Hence $\norm{\cL_0X}_{\HS}\le15\norm{X}_{\HS}$ and
\begin{equation}
 \norm{b(\rho)-b(\rho_*)}_2\le60\delta.
\end{equation}
Combining these bounds at $\delta\le10^{-12}$ yields
\begin{equation}\label{eq:793}
 \begin{aligned}
 &\norm{\Delta_\rho}_{\rm pair}\\
 &\quad<\frac{13000000(10^{-12}+60\cdot10^{-12})}{1-4\cdot13000000\cdot10^{-12}}\\
 &\quad=\frac{793}{999948}<\frac1{1000}.
 \end{aligned}
\end{equation}
Equations~\eqref{eq:baselinefloor} and \eqref{eq:choiisometry} now prove $J(\Phi_e^\rho)\succ I_{16}/125$. Hermiticity preservation is also exact: for Hermitian $\rho$, the Pauli coefficients, $C_e(\rho)$, its true inverse, and $b(\rho)$ are real. Thus the correction has real transfer coefficients in a Hermitian Pauli basis. Its zero identity-output row proves trace preservation of the corrected channel. Equation~\eqref{eq:faithful4} ensures that every Hermitian trace-one matrix in the ball is a faithful state. This proves the stationarity and positivity part of Theorem~\ref{thm:four}. At the rational proxy the verifier also constructs the exact inverses and corrected maps and obtains zero in every stationarity equation; that additional finite test checks the orientations and normalizations used in the analytic definition.

\subsection{Mixing and local rigidity}
Let $D_e(X)=I_e/4\otimes\Tr_eX$. The strict Choi floor gives
\begin{equation}\label{eq:resetcomponent}
 \Phi_e^\rho=\alpha D_e+(1-\alpha)\Psi_e,
 \qquad\alpha=4/125,
\end{equation}
with $\Psi_e$ a channel. The edge depolarizers commute and their product is the full-system maximally mixed replacement, since the three edges cover all four sites. In
\[
 e^{\cL_\rho}=e^{-3}\sum_{n=0}^{\infty}
                 \frac{(\Phi_{13}^\rho+\Phi_{23}^\rho+\Phi_{34}^\rho)^n}{n!},
\]
the six length-three orderings using each edge once contribute a total replacement weight $p=e^{-3}\alpha^3$. The rest is a positive channel combination. The same contraction argument used for \eqref{eq:mix3} proves \eqref{eq:mix4}, including uniqueness and convergence. There is no global reset among the elementary generator terms; the full replacement occurs as a component of their semigroup expansion.

For a preserving channel on edge $e$, its complete transfer matrix $X$ obeys $XC_e=C_e$, so invertibility forces $X=I$. The complement pair has coefficient matrix $C_e^{\mathsf T}$ and is rigid too. The three cuts
\[
 13\mid24,\qquad23\mid14,\qquad34\mid12
\]
therefore cover all six two-site subsets. One-site preservation would extend by identity to two-site preservation, proving the remaining four statements on the entire numerical ball. Each corrected channel has full-rank Choi matrix, whereas identity has rank-one Choi matrix. Its individual target defect cannot vanish.

The four three-site regions at the central Gibbs point are covered by Proposition~\ref{prop:stars}, not by these square operator-Schmidt matrices. Lemma~\ref{lem:rigidityopen} gives a neighborhood of full proper-subsystem rigidity; intersecting this rigidity neighborhood with the sampling ball gives full coexistence on an open set. The present certificate does not give a numerical radius for those last four regions. This completes Theorem~\ref{thm:four} with its stated distinction between ten and fourteen subsystems.

\subsection{A local-energy neighborhood}
For $\rho_s=e^{-\beta(H+sV)}/Z_s$, normalized Duhamel differentiation gives
\[
 \partial_s\rho_s=-\beta\int_0^1\rho_s^{1-u}
       \bigl(V-\Tr(\rho_sV)I\bigr)\rho_s^u\,du.
\]
Schatten H\"older bounds each uncentered product in trace norm by $\norm V$; the normalization term has the same bound. Integration gives
\begin{equation}\label{eq:Gibbsperturb}
 \begin{aligned}
 &\norm{\rho_\beta(H+V)-\rho_\beta(H)}_{\HS}\\
 &\quad\le\norm{\rho_\beta(H+V)-\rho_\beta(H)}_1\\
 &\quad\le2\beta\norm V.
 \end{aligned}
\end{equation}
At $\beta=1/200$, the global operator-norm condition $\norm V\le10^{-10}$ puts the Gibbs target in \eqref{eq:ball4}. Restricting $V$ to arbitrary one-site and original-edge Hermitian terms yields a full-dimensional neighborhood in the prescribed local-energy family. The channels depend on the new target. This is not the assertion that one unchanged generator prepares all nearby Gibbs states, or that an arbitrary sampled state's logarithm is local. The latter distinction matters in comparison with the quasi-local effective-energy construction of Arad, Firanko, and Gurevich \citep{Arad2025}.

\section{Why a common linear defect witness cannot suffice}\label{sec:witness}
\begin{proposition}[Interior cancellation excludes common linear witnesses]\label{prop:noW}
Let local channels $\Phi_e$ have strictly positive Choi matrices, satisfy $\sum_e(\Phi_e-\Id)(\rho)=0$, and suppose the combined signed local evaluation is onto $\operatorname{Herm}_0$. If Hermitian $W$ satisfies
\begin{equation}\label{eq:commonW}
 \Tr W[(\Psi_e-\Id)\otimes\id](\rho)\ge0
\end{equation}
for every channel on every allowed edge, then $W$ is scalar.
\end{proposition}
\begin{proof}
Applying \eqref{eq:commonW} to the stationary-sum channels gives nonnegative numbers with sum zero; each is zero. For every local Hermiticity-preserving, trace-annihilating map $T_e$, strict Choi positivity makes $\Phi_e\pm\epsilon T_e$ channels for sufficiently small $\epsilon>0$. The two signs force $\Tr WT_e(\rho)=0$. Surjectivity makes $W$ orthogonal to every traceless Hermitian matrix, hence scalar.
\end{proof}
This is the standard interior/separation argument, not a new duality principle. Its hypotheses are supplied throughout the three-spin sampling ball by Appendix~\ref{app:threeball}, and throughout the four-spin ball by \eqref{eq:rightinverse4}--\eqref{eq:793}. Thus no nonscalar Hermitian \emph{linear} target-defect witness is simultaneously nonnegative on all those edge-channel cones. The positive single-subsystem witness \eqref{eq:positivewitness} does not contradict this result: it need not have the required sign on another edge. Nonlinear witnesses and differently restricted channel classes are outside the proposition.

\section{Discussion and boundaries}\label{sec:discussion}
The results separate two questions that cannot be answered by the same local test. Generic large chains have no dissipative stationary direction even in the enlarged signed spaces of Theorem~\ref{thm:generic}. The obstruction survives arbitrary-distance pair contacts and, separately, coherent and dissipative operations on consecutive triples. Producing one witness at each length requires control of every cross-block operator and of the first-order repair space; a dimension count alone does not establish transversality on the Gibbs manifold.

The small stars demonstrate a different possibility. Every individual proper-region preserver is trivial, but interior physical edge channels can cancel their nonzero defects and prepare the target. The three-spin example exposes the mechanism in three correlation coefficients and an ordered replacement identity. The connected four-spin example shows that it is not a consequence of a detached spectator, and the exact correction supplies a full-dimensional target neighborhood. These are not counterexamples to the large-size theorem: their sizes and, for the four-spin example, topology are different. The four-spin star has no spanning path, and the generic spanning-path corollary is not a star no-go theorem in any case.

Strict locality here is elementary map or jump support, not the gate size of a circuit implementing a larger operation. No lower bound on circuit depth, ancilla cost, state-preparation complexity, or approximate steady-state accuracy follows from the generic exact-rank result. The finite sampling constants concern fixed unit-rate noise-only generators, not thermodynamic mixing. A microscopic derivation from a weakly coupled thermal reservoir is not supplied. The separate consistency requirements in weak-coupling master-equation analyses, including the population/coherence consistency analysis of Ref.~\citep{Tupkary2022} and the multiple-bath semidefinite framework of Sarma and collaborators \citep{Sarma2026}, should not be identified with the exact engineering problem posed here.

Several questions remain consequential. The general fixed-support-length gluing implication still lacks certified or analytic seeds for every fixed support length. The consecutive-triple and arbitrary-pair rigidity results do not establish rigidity of their union. The universal signed three-body directions in Appendix~\ref{app:threebody} make a positivity-aware question necessary for nongeometric higher-body support. On the constructive side, neither a four-site-path certificate nor a rigorous path obstruction was obtained in the retained search. Larger connected samplers, useful robustness radii, and scaling of exact mixing remain unproved. The narrow hot interval and the $10^{-12}$ four-spin ball are mathematical existence statements, not experimental tolerance estimates.

Related passivity, cooling, and collective-access calculations in the retained research concern different cones, temperatures, and geometries. They are not premises of the present stationarity theorems. The accompanying deferred-findings note preserves their scopes and source paths for later use.

\section{Evidence and formal scope}\label{sec:verification}
This is an analytic, computer-assisted manuscript. The exact finite seed and sampler certificates are supplied with their verifier sources \citep{C151data}. Floating-point calculations propose witnesses; exact integer/rational checks decide the retained finite rank, residual, and positivity inequalities. The unbounded-length gluing, Gibbs analytic genericity, no-disturbance/logarithmic argument, and semigroup contraction are ordinary mathematical proofs, not claims delegated to a numerical tolerance.

The retained replay records report successful isolated executions of the supplied pair, triple, and arbitrary-pair seed verifiers, three three-spin checks, and both four-spin implementations. These are executions of supplied code, not independent implementations of the entire proof. Appendix~\ref{app:evidence} and the accompanying claim-to-evidence map link claims to actual files and distinguish their validation histories.

Formal coverage is narrower. The imported $28$ Lean~4.34.1 modules cover selected sparse-GKS, support, weighted-commutant, and three-spin matrix statements. Ten later Lean~4.35.0-rc4 modules cover the literal four-spin correction and its norm bound, conditional on the actual inverse and numerical-enclosure premises. Their retained cold-build records are not a new build performed for this revision. The final correction's real-transfer argument and physical norm isometries remain outside the accepted formal scope, as do complete positivity of the corrected maps, neighborhood and mixing proofs, and the general analytic arguments above. These distinctions describe proof modalities, not mathematical omissions or a percentage of the article verified. Four further modules verify the pair/triple domain inclusion, conditional kernel restriction, literal seed-domain membership, and block covers used in the $12/18$ corollary; the seed certificates and gluing/genericity arguments retain their external evidence. Full signatures, toolchain pins, acceptance records, and exclusions are retained in Appendix~\ref{app:evidence} and the accompanying formal-scope note.

\clearpage
\onecolumn
\appendix
\section{Complete coordinates and locality graphs}\label{app:coordinates}
A Hermiticity-preserving, trace-annihilating map on $r$ qubits has real dimension $16^r-4^r$. In a Hermitian operator basis its output identity row is zero and all remaining coefficients are real. The canonical Hamiltonian plus Hermitian GKS coordinates in \eqref{eq:signedgks} have the same dimension and are unique after removing scalar Hamiltonians and scalar jump coordinates. For overlapping interval maps, identical global Pauli coordinates must be identified, not counted once for each interval. This gives
\begin{align}
 M_r(N)&=(N-r+1)(4^r-1)-(N-r)(4^{r-1}-1),\\
 \dim\cV_r(N)&=(N-r+1)(16^r-4^r)
                    -(N-r)(16^{r-1}-4^{r-1}).\label{eq:dimVr}
\end{align}
For $r=2$ these are $12N-9$ and $228N-216$; for $r=3$ they are $48N-81$ and $3792N-7344$. The ring formulas for $N>2r$ are respectively $3\cdot4^{r-1}N$ and $(15\cdot16^{r-1}-3\cdot4^{r-1})N$.

For arbitrary pairs the operator count is $M=3N+9\binom N2$. The one-site map coordinates contribute $12N$, while the genuinely new coordinates for each pair contribute $240-24=216$. Hence
\begin{equation}\label{eq:dimpair}
 \dim\cV_{[2]}(N)=12N+216\binom N2=108N^2-96N.
\end{equation}
These counts describe the domain; they do not prove a nonzero Gibbs-manifold minor.

For the geometric forbidden graph on an open chain with $N\ge2r+1$, any on-site active coordinate at a site $i$ has a forbidden relation to an endpoint at distance at least $r$. The two endpoint groups are themselves adjacent in the forbidden graph. The three sites $1,r+1,2r+1$ form an odd cycle. Any Pauli label whose support fits in an $r$-interval has an active on-site label whose union does not fit in such an interval; when both endpoints would fit, the two resulting interval-length inequalities would force $N\le2r-1$. Thus all active labels join the connected on-site graph and every inactive label is covered. The cycle argument uses $N\ge3r$: a site outside an $r$-neighborhood and the three separated sites $1,r+1,2r+1$ give the corresponding connections. The attained length thresholds are well within these sufficient bounds.

For arbitrary pairs, distinct active bond supports form a complete multipartite forbidden graph; three distinct supports give a triangle. Every site has a nonincident active bond in the certified seeds and their chain tilings. Every missing two-site label has a different active bond, with support union of size at least three. These facts verify the hypotheses of Lemma~\ref{lem:transfer}, including inactive coordinates. A graph that is only bipartite need not eliminate the rank-two compression residual. Such a residual is not automatically a physical stationary generator; the omitted coherent block and positivity constraints remain separate.

\section{How the finite seed certificates prove their claims}\label{app:seeds}
\subsection{Integer and finite-field seeds}
For the six-/seven-spin pair seeds, the full Pauli coefficient dictionaries are fixed integers in $\{-3,-2,-1,1,2,3\}$. The verifier reconstructs the Hermitian Gaussian-integer matrices, checks exact annihilating polynomials of degrees $64$ and $128$, and proves those polynomials irreducible modulo $13$ and $61$. Irreducibility over $\mathbb Q$ follows. Since the polynomial degree equals the matrix dimension, it is the minimal and characteristic polynomial, and characteristic-zero eigenvalues are simple. Hermiticity makes them real.

The six-site modular eigenvector uses eigenvalue $14$ modulo $17$, with $i$ represented by $4$; the characteristic derivative is nonzero there. The augmented local orbit has rank $63$, and each end's Krylov matrix has rank $64$. The seven-site test uses eigenvalue $3$ modulo $5$, with $i$ represented by $2$; the corresponding ranks are $75$ and $128$. The irreducibility and eigenvector primes serve different purposes.

To transport these minors, take a nonzero column of $\operatorname{adj}(zI-H)$ at the simple modular root. A modular nonzero orbit or Krylov minor is the specialization of a Gaussian-integer polynomial minor not divisible by the characteristic polynomial. That polynomial remains irreducible over $\mathbb Q(i)$: adjoining $i$ to a real degree-$d$ eigenvalue field doubles its degree, leaving degree $d$ over $\mathbb Q(i)$. Therefore the minor cannot vanish at any characteristic-zero eigenvalue. This certifies the orbit property at the ground state, not just at an unspecified modular state. In a simple spectral basis the boundary Krylov determinant is a Vandermonde determinant times all ground-to-excited transition amplitudes, so full rank certifies every one of those amplitudes as nonzero.

\subsection{Dyadic spectral and inverse certificates}
The nine-/ten-spin certificates avoid characteristic polynomials of prohibitive size. They freeze a dyadic approximate eigenbasis $A$ and diagonal approximate eigenvalues $\Lambda$, and bound exactly
\[
 \norm{A^\dagger A-I}\le\eta<3/4,\qquad
 \norm{HA-A\Lambda}\le\varepsilon.
\]
Thus $\norm{A^{-1}}<2$. The matrix $A^{-1}HA=\Lambda+A^{-1}(HA-A\Lambda)$ has eigenvalues in radius-$2\varepsilon$ disks about the diagonal entries. The certificates check their disjointness. Along the homotopy from $\Lambda$ to this matrix the disks remain separated, giving one eigenvalue per disk with algebraic multiplicity. Merely covering a spectrum without counting multiplicities would not certify the ground state.

A much more accurate dyadic ground-vector proposal $v$ then has exact residual and separation bounds. If $w=P_0v$ is its actual ground-space projection, those bounds give $\norm{v-w}\le\epsilon_g$, with $w\ne0$. Build the augmented orbit, delete one Hamiltonian coordinate with nonzero coefficient, and select an $M\times M$ row minor. For an exact rational inverse proposal $B$,
\begin{equation}\label{eq:seedneumann}
 \norm{I-BC(w)}_\infty
 \le\norm{I-BC(v)}_\infty+\norm B_\infty M\epsilon_g<1.
\end{equation}
This proves the true orbit minor nonsingular. Excited-vector residuals, normalization errors, and distinct spectral enclosures similarly certify the end transition amplitudes. The arithmetic checks use integer or rational inequalities with explicit overflow control where machine integer products are used. No SVD threshold, eigensolver result, or proposed inverse is trusted as a proof by itself.

The full inputs and implementations are supplied at the following paths, relative to \artifact:
\begin{center}\small
\begin{tabular}{p{.21\textwidth}p{.70\textwidth}}
\toprule
Input & Locations \\
\midrule
Pair seeds & \file{DRE1/results/gluing_seed_n6.json}, \file{gluing_seed_n7.json} in the same directory; \file{DRE1/code/verify_gluing_seeds.py} \\[3pt]
Triple seeds & \file{DRE2/results/radius3_seed_n9/}, \file{DRE2/results/radius3_seed_n10/}; \file{DRE2/code/verify_radius3_seeds.py} \\[3pt]
All-pairs seeds & \file{DRE3/results/}; \file{DRE3/code/verify_allpairs_seeds.py}; the input filenames are explicitly resolved by that self-contained verifier \\[3pt]
Analytic bridges & \file{DRE2/derivations/FINITE_RANGE_GLUING.md}, \file{DRE3/derivations/ALLPAIRS_GLUING.md}, and their seed-certification documents \\
\bottomrule
\end{tabular}
\end{center}
The fresh replay logs accompany this manuscript separately from the unchanged supplied records. Historical proposal searches are not proof premises. The earlier five-spin rank-$923$ certificate is also retained, including its separate exact binding of the saved dyadic density to the stated Hamiltonian; it is not required for the seed-based proof of Theorem~\ref{thm:generic}.

\section{The three-spin right inverse and neighborhood}\label{app:threeball}
Work at the endpoint $\rho_*=\rho_{\beta_3}(H_3)$ in this appendix only. For a traceless Hermitian $Y$, let $y_{ijk}=\Tr[(\sigma_i\otimes\sigma_j\otimes\sigma_k)Y]$, with $\sigma_0=I$. Define trace-annihilating local maps by
\begin{align}
 T_{13}(I\otimes I)&=\sum_{(i,k)\ne(0,0)}y_{i0k}\,\sigma_i\otimes\sigma_k,\nonumber\\
 T_{13}(I\otimes\sigma_\alpha)&=
 \frac1{c_{23}}\sum_{(i,k)\ne(0,0)}y_{i\alpha k}\,\sigma_i\otimes\sigma_k,
 \qquad \alpha=1,2,3,\nonumber\\
 T_{13}(\sigma_i\otimes\sigma_k)&=0\quad(i\ne0),\label{eq:R3}\\
 T_{23}(I\otimes I)&=\sum_{\alpha=1}^3y_{0\alpha0}\,\sigma_\alpha\otimes I,
 \qquad T_{23}(P)=0\quad(P\ne I).\nonumber
\end{align}
Substitution into \eqref{eq:rho3} gives $(T_{13}+T_{23})(\rho_*)=Y$. There are $18$ unit columns and $45$ columns weighted by $c_{23}$; the corresponding coefficient minor is $c_{23}^{45}$. In unnormalized Pauli expansion coordinates it is $c_{23}^{45}/8^{63}$. Since $|c_{23}|>1/30$ at the endpoint, this right inverse $R_*$ obeys
\begin{equation}
 \norm{R_*Y}_{\rm pair}\le30\sqrt8\norm Y_{\HS}.
\end{equation}
Here the pair norm is the Euclidean sum of local Pauli-transfer Frobenius norms, equal to the Euclidean sum of Choi Hilbert--Schmidt norms.

Let $M_\rho$ be the two-edge defect evaluation on trace-annihilating local maps. For $\delta=\norm{\rho-\rho_*}_{\HS}$, Cauchy--Schwarz over the two maps gives
$\norm{(M_\rho-M_{\rho_*})R_*}\le120\delta$ as an induced Hilbert--Schmidt norm on target defects. The baseline channels in \eqref{eq:phi3}--\eqref{eq:reset3} each have Hilbert--Schmidt induced norm less than two, as follows from their orthogonal Pauli input/output sectors and \eqref{eq:box}. Thus $\norm{\cL_3}_{\HS\to\HS}\le6$.

For $\delta\le10^{-5}$, define
\begin{equation}
 \Delta(\rho)=-R_*[M_\rho R_*]^{-1}\cL_3(\rho).
\end{equation}
The inverse exists by the Neumann criterion, stationarity becomes exact, and
\begin{equation}
 \norm{\Delta(\rho)}_{\rm pair}
 \le\frac{180\sqrt8\,\delta}{1-120\delta}
 \le\frac{9\sqrt2}{2497}<\frac3{500}.
\end{equation}
The baseline Choi floor $1/100$ therefore leaves a corrected floor $1/250$ on both channels. Each contains a maximally mixed edge replacement component of weight $2/125$. One ordered two-edge word has weight $e^{-2}/2$, giving the conservative replacement coefficient $2/(15625e^2)$ and \eqref{eq:mix3ball}. This proof also gives the surjectivity and strict interior required by Proposition~\ref{prop:noW} on the whole ball.

Faithfulness of the endpoint and the numerical ball follows directly from its spectral weights. Equation~\eqref{eq:Gibbsperturb}, with $2\beta_3=\log(101/100)<1/100$, places every $H_3+V$ with $\norm V\le10^{-3}$ at the fixed temperature inside the sampling ball. To retain the energy graph, restrict $V$ to one-site and original-edge terms. All-six-subsystem rigidity may require a smaller neighborhood; the sampling radius does not certify it by itself. Table~\ref{tab:budgets} compares the two correction budgets.

\begin{table}[ht]
\centering\small
\begin{tabular}{lcccc}
\toprule
Target & HS radius & Baseline Choi floor & Correction bound at radius & Retained Choi floor\\
\midrule
Three-spin endpoint & $10^{-5}$ & $1/100$ & $9\sqrt2/2497<3/500$ & $1/250$\\[3pt]
Four-spin Gibbs point & $10^{-12}$ & $9/1000$ & $793/999948<1/1000$ & $1/125$\\
\bottomrule
\end{tabular}
\caption{Certificate budgets, not measured eigenvalues or optimized tolerances. The correction bounds use the Euclidean sum of local Choi Hilbert--Schmidt norms, so each bounds every individual Choi perturbation. The channels vary with the target. Sampling holds on the displayed balls; all-proper-subsystem rigidity is only asserted on an unspecified smaller neighborhood. The four-spin ball additionally certifies all one- and two-site rigidity.}
\label{tab:budgets}
\end{table}

\section{Complete compact data for the four-spin maps}\label{app:fourdata}
The baseline parameters in \eqref{eq:eightparams} have the following numerators, with common denominator $2^{44}$. Edge order is the displayed order of tensor factors, including $(3,4)$ for the last edge.
\begin{center}\small
\begin{tabular}{crrrr}
\toprule
Edge & $a$ & $b$ & $c$ & $d$\\
\midrule
13&$-765282073357$&$6937216517839$&$352186174454$&$-775807374155$\\
23&$-336746041889$&$7097421548963$&$320187488273$&$-362865932702$\\
34&$-43871691827$&$15941447592810$&$-52517151914$&$359722056866$\\
\bottomrule
\end{tabular}
\par\medskip
\begin{tabular}{crrrr}
\toprule
Edge & $e$ & $h$ & $k$ & $g$\\
\midrule
13&$16379778843943$&$6629344403775$&$-2026265106547$&$2159318721902$\\
23&$16243220753970$&$6626099644032$&$-2083804758759$&$2200891571487$\\
34&$7063748499161$&$6339844249453$&$-2351724911552$&$2476750494661$\\
\bottomrule
\end{tabular}
\end{center}
The three $16\times16$ dyadic inverse witnesses, along with these parameters and their conventions, are in \file{DRE13/evidence/COMPACT_WITNESS.json}. They are certification data, not additional free parameters of the final maps. The target definition \eqref{eq:H4target}, assignment rule \eqref{eq:rightinverse4}, and correction \eqref{eq:exactcorrection} specify the actual sampler without any floating tolerance.

The primary verifier \file{DRE13/code/verify_certificate.py} uses Python integers and fractions. The second implementation \file{DRE13/independent/verifier.py} constructs literal SWAP Hamiltonians and complex matrix-unit maps rather than relying on the primary Pauli-product implementation. Both check source binding, Choi normalization and transpose signs, exact TP, inverse residuals, and the neighborhood inequalities. The first also constructs the corrected maps at the rational proxy and verifies exact zero stationarity there. Negative controls reject a missing physical $D_{34}$ interaction, incorrect Choi transpose or normalization, and an invalid inverse witness. Neither verifier treats the small baseline residual as zero. Table~\ref{tab:budgets} records the corresponding strict Choi margin.

\section{A boundary of the signed method at three-body support}\label{app:threebody}
For any genuine two-body Hamiltonian $H$ and Hermitian one-body sum $A$, the map
\begin{equation}\label{eq:doublecomm}
 T_A(X)=-[A,[H,X]]
\end{equation}
is Hermiticity-preserving, trace-annihilating, and a sum of maps on arbitrary subsets of at most three sites. It fixes every function of $H$. In canonical traceless-Pauli coordinates its data are
\begin{equation}
 C=ha^{\mathsf T}+ah^{\mathsf T},\qquad K=\tfrac i2[H,A].
\end{equation}
An active genuine two-body row makes $A\mapsto C$ injective on the $3N$-dimensional one-body span. Thus there are at least $3N$ independent non-Hamiltonian signed stationary directions, in addition to $-i[H,\cdot]$.

Every nonzero such $C$ is indefinite. Indeed $h$ and $a$ are linearly independent because $h$ has a genuine two-body component, and the nonzero eigenvalues on their span have opposite signs. Therefore this explicit module contains no nonzero dissipative GKSL generator, even after coherent correction. It disproves a one-dimensional \emph{signed} arbitrary-three-body kernel, not physical three-site sampling.

A related support caution is global dephasing $-\tfrac12[H,[H,\cdot]]$. Its signed map expansion can have body order four for a two-body chain with disjoint active bonds, while its rank-one canonical GKS matrix $hh^{\mathsf T}$ forces every nontrivial jump in a positive representation to be proportional to $H$. A low-body-order signed-map expansion is not a decomposition into positive generators with equally small individual jumps. These algebraic observations delimit the method; they are not new general dissipation principles.

\section{Claim-to-evidence anchors and imported formal coverage}\label{app:evidence}
Proof and certificate paths in the table are relative to \artifact. The companion file \file{notes/CLAIM_EVIDENCE_MAP.md}, relative to the package root, gives a more detailed working index and replay receipts.
\begin{center}\small
\begin{tabular}{p{.24\textwidth}p{.66\textwidth}}
\toprule
Manuscript result & Retained proof/evidence anchor \\
\midrule
Theorem~\ref{thm:generic} & \file{DRE1/derivations/WEAK_LINK_GLUING.md}; \file{DRE2/derivations/FINITE_RANGE_GLUING.md}; \file{DRE3/derivations/ALLPAIRS_GLUING.md}; seed data in Appendix~\ref{app:seeds} \\[3pt]
Lemma~\ref{lem:closure}, Proposition~\ref{prop:stars} & \file{DRE11/derivations/HAMILTONIAN_INTERACTION_CLOSURE_FINAL.md}; \file{DRE13/PROOFS.md}, Sec.~8; prior structural results \citep{Koashi2002,Hayden2004} \\[3pt]
Identity~\eqref{eq:positivewitness} & \file{DRE11/derivations/NONHERMITIAN_MOMENT_WITNESS.md}; the differential reduction is displayed in Section~\ref{sec:moment} \\[3pt]
Theorem~\ref{thm:three}, Appendix~\ref{app:threeball} & \file{DRE12/derivations/DISTRIBUTED_EDGE_SAMPLER.md}; \file{DRE12/derivations/FINAL_AUDIT_AND_QUANTITATIVE_NEIGHBORHOOD.md} \\[3pt]
Theorem~\ref{thm:four} & \file{DRE13/PROOFS.md} and \file{DRE13/evidence/COMPACT_WITNESS.json} \\
\bottomrule
\end{tabular}
\end{center}

Formal acceptance is governed by \file{FINAL_LEAN/REPLAY_MODULES.json}, not by draft logs or suggestive theorem names. The exact toolchain pin is Lean~4.34.1 with mathlib revision \file{d13f23b723b8a846827a245b89c10fc7d3f11612}. The accompanying package retains the three replay-segment receipts, \file{FINAL_LEAN/supervisor/ACCEPTED_SOURCE_FREEZE.json}, and \file{COMPLETE_AXIOM_INVENTORY.json} in that directory. The scope summary is \file{notes/FORMAL_VERIFICATION_SCOPE.md} at package root. The full historical ledgers, including \file{FINAL_LEAN/supervisor/CLAIM_THEOREM_LEDGER.md}, \file{FORMAL_COVERAGE_LIMITS.md}, and \file{FINAL_EVIDENCE_AUDIT.json} in that supervisor directory, are retained with the source signatures and acceptance receipts.

For Lemma~\ref{lem:transfer}, \file{SparseGKS.sparse_zero_of_matrix_sandwich} starts from the actual finite complex sandwich, complex kernel equality, Hermiticity, and forbidden graph assumptions. Its support specialization does not prove the finite seeds or weak-link hypotheses. For the three-spin sampler, \file{EdgeSampler.matrix_stationarity}, \file{matrixA_defect_formula}, \file{matrixB_defect_formula}, and \file{matrixAB_literal} concern actual complex matrix maps with their stated coefficient assumptions. \file{DRE12Integration.source_bound_sampler_choi_floors} joins the source scalar interval to literal Choi positivity. Finite weighted commutant results include \file{C00102FinalRigidity.weighted_commutant_scalar}; they do not themselves prove the general preserver lemma.

The separate publication extension is retained under \file{verification/LEAN_DRE13/}, with ten source files listed in \file{LEAN_MODULES.txt}, the cold-build receipt and the qualified coverage statement. Its source-level anchor is \file{C151DRE13.Physical.source_physical_corrected_tp_and_stationary}. It uses the literal source baselines and actual tensor lifts, with the premise that every actual target correlation determinant is a unit. It proves physical trace preservation and exact stationarity, rather than assuming stationarity. \file{C151DRE13.correction_pairNorm_le} supplies the no-extra-edge-factor bound from the actual inverse operator-norm hypotheses; the numerical source margin remains conditional on its enclosure premises.

The retained accepted records establish only their own signatures. The interpretation bridges and exclusions in Section~\ref{sec:verification} remain explicit. The corrected-transfer reality/Hermiticity-preservation argument in Section~\ref{sec:four} and the physical norm isometries are mathematical statements outside the accepted Lean coverage. All $28$ historical accepted source files are retained and match their frozen hashes. Those modules were not rebuilt in either later publication supplement. This paper does not convert module or audit counts into a verification fraction or internal model criticism into external peer review.

The focused pair-threshold supplement is retained under \file{verification/LEAN_PAIR_THRESHOLDS/}. Its four modules verify inclusion of the actual complex adjacent-pair Pauli span in the triple span, restriction of the Hamiltonian-span kernel under the retained complex triple-kernel premise, pair-domain membership of the four literal $6,7,9,10$-spin seed Hamiltonians, and finite block lists covering every open length $N\ge12$ with at least two blocks and every ring length $N\ge18$ with at least three. The exact accepted sources, cold-build receipt and qualified review are supplied with the supplement. Its seed-kernel instantiations retain the external triple-kernel equality as a premise; they do not construct the physical centered action or re-certify the seed spectra, ranks or boundary transitions. General product/weak-link gluing, rank lifting, physical signed-GKS transfer and finite-temperature analytic genericity remain separately supported external arguments. This four-module validation did not rebuild or reaccept the earlier $28+10$ modules.

\section*{Research contributions and AI involvement}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst workflow, developed controls, and supervised the research, criticism, repair, formalization, and publication preparation. AI models contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, criticism, formalization, and writing, including reconstruction of this manuscript. These contributions should not be read as a claim that Mark personally performed every derivation or source-code proof. Catalyst scenarios were prompts for scientific exploration, not proof evidence; this candidate alone does not demonstrate that the catalyst method improves scientific outcomes.

The retained internal AI criticism and formal-verification records are distinct from external human peer review. No external review, collaboration, or endorsement by the cited authors is implied. The analytic arguments outside the accepted formal scope remain priorities for specialist review.

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited where their methods and results enter, particularly the reconstruction, no-disturbance, parent-Lindbladian, and Gibbs-sampling work that provides the framework for the present statements, and the contributors to Lean and mathlib. The accompanying review package contains editable manuscript sources, the unchanged supplied scientific inputs through the four-spin extension, exact witnesses, fresh replay receipts, independent finite checks, a versioned literature index, and a revision/change ledger. Public deposition and a persistent data identifier remain to be arranged before submission. The seventeen originally supplied comparison PDFs and seven additional indexed PDF files are retained locally; the source/version index distinguishes saved versions and remaining access limitations. Their availability in the private review collection does not establish permission for public redistribution.

\renewcommand{\bibfont}{\small}
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}